\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=0.96in,vmargin=0.84in]{geometry}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={Sublinear information across a planar Ising annulus},pdfauthor={Yan Ru Pei},pdfkeywords={Ising model, mutual information, Gibbs states, spin glass, link overlap}}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\pr}{\mathbb P}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\mi}{\mathsf I}
\newcommand{\en}{\mathsf H}
\DeclareMathOperator{\KL}{D}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\title{\bfseries Sublinear information across a planar Ising annulus}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 12, 2026\\[4pt]\small\DOI{10.5281/zenodo.25134762}}
\begin{document}
\maketitle
\begin{abstract}
How much can the spins on and outside the rim of a large square tell us about a smaller concentric square? For a stationary zero-field Ising model on the square lattice with integrable nearest-neighbor couplings at positive finite temperature, we prove that the mutual information given the couplings is $o(L)$ when the inner side is $L$ and the outer side is $3L$. This includes signed couplings and arbitrary mixtures of Gibbs states. The proof constructs a cut of small expected cost for one of the two colors of the overlap of independent samples. We also show that the outer rim carries $o(L)$ information about the inner couplings given all the other couplings. In the Gaussian Edwards--Anderson model this gives a lower bound on the probability of small link overlap when the two samples share a thermal boundary.
\end{abstract}

\section{Information through a buffer}

Write $Q_L$ for an $L$ by $L$ square of sites in $\Z^2$ and $Q_{3L}$ for the square obtained by adding $L$ layers on every side. The rim of a square consists of its sites with a neighbor outside. Let $(J,S)$ be stationary under translations. The nearest-neighbor couplings $J_e$ have finite first moments. Given $J$, the signs $S_x$ have a Gibbs law $\mu_J$ at $0<\beta<\infty$. Thus, given the exterior of any finite set, the conditional mass of its spins is proportional to
\[
 \exp\Big(\beta\sum_{e=xy} J_e S_xS_y\Big),
\]
where the sum is over edges meeting the set. There is no external field. Write $\mi$ for mutual information and $\en$ for entropy in nats. Conditioning on $J$ in an information quantity includes averaging over $J$.

\begin{theorem}\label{main}
Let $U$ be the rim spins of $Q_{3L}$ and $I$ the set of internal edges of $Q_L$. Then
\begin{align}
 \mi(S_{Q_L};S_{Q_{3L}^c},U\mid J)&=o(L),\label{sep}\\
 \mi(J_I;U\mid J_{I^c})&=o(L).\label{coupling}
\end{align}
In \eqref{coupling}, $I^c$ includes all remaining edges of the plane.
\end{theorem}

Given $J$ and the rim, the farther exterior conveys no additional information about the interior. Counting the spins on a separating rim gives an upper bound of order $L$ in \eqref{sep}. To improve it we use a two-sample switching argument from \cite[Lemma 3]{two}. Color each vertex by the product of the two spins there. If there is no infinite plus cluster, we can cut the few plus paths reaching far from an intermediate perimeter. If there is one infinite plus cluster, we use it to build most of a circuit that blocks minus paths. The latter argument works even if an infinite minus cluster is also present. The cost of a cut is the sum of the absolute couplings on its edges. Switching bounds the information by a constant times the expected cost plus two bits.

\begin{corollary}\label{label}
Suppose, given $J$, a label $A$ selects a Gibbs state for the same specification and $S$ is then sampled from that state. Under the stationarity and integrability assumptions above,
\[
 \mi(S_{Q_L};A\mid J)=o(L).
\]
\end{corollary}
\begin{proof}
Given $J,U$, the interior law is the same for every label. Apply data processing and \eqref{sep}.
\end{proof}

This applies to a pure-state label, to a Gibbs state sampled from a metastate, and to the pair of these labels. H\"oller and Read \cite[Appendix A]{HR} bound pure-state information by the entropy of the window boundary. For a countable label law this already gives $o(L)$ by first keeping finitely many atoms and grouping the rest. The finite label costs bounded entropy and the residual term is at most the residual mass times the boundary bound. One can argue at fixed disorder and then use bounded convergence after dividing by $L$. Corollary~\ref{label} needs no restriction on the label law. Read \cite[(3.60), (3.67), (3.73)]{Read} gives surface bounds and identifies a far-exterior limit with the complexity of a fixed window. In \eqref{sep} the window grows with the width of the annulus. The little-$o$ bound does not specify a power saving.

In the Gaussian application we sample the outer rim in equilibrium and fill the square twice independently with that rim fixed. The link overlap averages the product of the two bond variables over the inner square. Theorem~\ref{tilt} gives a lower bound at every exponential scale $e^{-\eta L}$, $\eta>0$, for the conditional probability of overlap at most $q+\epsilon$ for typical first samples and environments, where $q$ is the mean overlap of two independent draws from the same parent state and $\epsilon>0$. An exponential upper bound below the pure-component mean, with the quantifiers in the last paragraph, would rule out variation of bond means among components of the sampled state. That upper bound is open.

\section{Cutting one color}

Draw $\sigma,\tau$ independently given $J$ with law $\mu_J$. Put $\rho_x=\sigma_x\tau_x$. The joint law of the couplings and samples is stationary since the conditional kernel commutes with translations almost surely. For each color use the graph induced by its vertices with nearest-neighbor edges.

\begin{lemma}\label{cut}
Take two nested axis-parallel lattice rectangles with sides of order $L$ and gaps of order $L$ on all four sides. In the band between their rims let $D$ be the minimum of $\sum_{e\in C}|J_e|$ over either choice of color and edge sets $C$ cutting every traversal in that color from one rim to the other. Then $\E D=o(L)$.
\end{lemma}
\begin{proof}
The site process $\rho$ has finite energy. Given $J$ and the exterior of a finite set for both samples, any prescribed colors inside have positive probability by the Gibbs formula. Conditioning down preserves positivity. By Burton--Keane uniqueness \cite{BK}, in the form of \cite[Theorem 7.9]{LP} on the transitive amenable square lattice, there is at most one infinite plus cluster almost surely.

Take an intermediate rectangular perimeter at distance at least $aL$ from both rims, for fixed $a>0$. On the event of no infinite plus cluster, cut all plus edges exiting this rectangle whose inner endpoint has a plus path to distance $aL/2$. The last exit of any plus traversal uses such an edge. The expected cost on this event is $o(L)$ by stationarity and dominated convergence applied to the edge weight times the indicator of the long path and the event.

On the event $F$ of a unique infinite plus cluster, put points around the perimeter at lattice spacings between $d$ and $2d$ along each side, including the corners. For fixed integer $d$ this is possible for large $L$. At each point choose a closest vertex of the cluster within graph distance $m$, breaking ties by a fixed order of displacements. If none exists, use the point itself. The two segments incident at each point use the same representative.

A segment succeeds if both points found cluster vertices and the two representatives are joined by a plus path within distance $R$ of the segment, where $R\ge 2m$. Use such a path on success. On failure use the straight segment and shortest paths to the representatives at its ends. This gives a closed walk. At fixed $m,d,R$ and large $L$ it winds once around the inner rectangle. Indeed each piece can be interpolated linearly to its base segment within the convex thickening of that segment, with matching endpoints throughout. Every traversal hits this walk, and on the square lattice it hits at a vertex. A minus traversal can hit only on a failed piece. Cut the incident minus edges at vertices on those pieces.

The expected weight of all edges meeting the two radius-$m$ balls per segment is $O(m^2)$ for $m\ge1$. For the deterministic straight parts truncate weights at $M$. The expected cost on $F$ divided by $L$ is bounded by a constant times
\[
 m^2/d + M\sup_s\pr(F\text{ and segment }s\text{ fails})
    + \sum_{e\in I_*}\E[|J_e|\mathbf1_{\{|J_e|>M\}}],
\]
where $I_*$ denotes the two outgoing edges at the origin. For fixed $m,d$ there are finitely many translated segment types. As $R$ grows, connectivity in the unique cluster bounds the limsup of the supremum by twice the probability of $F$ and no infinite-cluster vertex within $m$ of the origin. This tends to zero as $m$ grows. Send $L,R,d,m,M$ to infinity in that order. This proves the estimate. The minimum in the lemma uses just the band, although the construction that bounds it used the full lattice.
\end{proof}

\begin{proof}[Proof of \eqref{sep}]
Take a band as in Lemma~\ref{cut} strictly between sets $A$ inside and $B$ outside. First take finite sets. Write $T_A,T_B$ for their spin patterns up to an overall sign on each set. At fixed disorder let $P$ be their joint law in one sample and $Q$ the product of their marginals.

In the finite region out through the outer rim, including exit edges, open bonds independently given the samples. Use probability $1-e^{-4\beta|J_e|}$ on edges satisfied by both samples, and zero elsewhere. An edge is satisfied if $J_e\sigma_x\sigma_y>0$ for the sample in question. Open edges join equal colors. Let $E$ be the event that one color has no open path from $A$ to the exterior of the region. For every pair of patterns $z$,
\[
 P(z)\pr(E\mid J,(T_A,T_B)(\sigma)=z)\le Q(z).
\]
Indeed choose a nonconnecting color $c$ on $E$ by a fixed tie rule and flip both samples on every open component of that color meeting $A$. These components are finite and contained in the finite region. To check invariance, condition on the exterior spins of both replicas. Opposite-color edges have joint weight one. For equal colors the joint weight expands as
\[
 e^{2\beta J_e\sigma_x\sigma_y}=e^{-2\beta|J_e|}
 \left[1+(e^{4\beta|J_e|}-1)\mathbf1_{\{J_e\sigma_x\sigma_y>0\}}\right].
\]
The second term selects the open bond. No open edge crosses the flipped set, so the operation preserves weight, colors and bonds. It is an involution. On $A$ the first sample becomes $-c\tau$, while on $B$ it is unchanged. Dropping $E$ after switching gives the product bound.

Conditional on both samples and $J$, closing every edge of a minimum cut ensures $E$ and has probability at least $e^{-4\beta D}$. Taking logarithms in the pattern bound and applying conditional Jensen gives
\[
 \mi(S_A;S_B\mid J)\le 2\log 2+4\beta\E D.
\]
The first term restores the two signs. This proves the assertion for $A=Q_L$ and $B$ the outer square's rim. Its exterior adds no information given the rim and $J$, by the Gibbs property. The same proof applies to separated rectangular bands with arbitrary finite exterior observations.
\end{proof}

\section{The rim and the inner couplings}

\begin{proof}[Proof of \eqref{coupling}]
For each of the four sides let $h_i$ be the limiting conditional entropy per site of a straight run in that direction given $J$. These limits exist by stationarity and subadditivity. We claim
\[
 \en(U\mid J)=3L\sum_i h_i+o(L),\qquad
 \en(U\mid J_{I^c})=3L\sum_i h_i+o(L).
\]
For the lower bound on the first entropy, trim $\lfloor\epsilon L\rfloor$ sites at both ends of every side. At fixed small $\epsilon>0$, each remaining side can be surrounded by a rectangular band with sides of order $L$ and gaps of order $\epsilon L$, excluding the other three trimmed sides. Thus each side shares $o(L)$ information with their union given $J$. By the chain rule the joint entropy of the trimmed sides is at least the sum of their entropies less $o(L)$. Divide by $L$ and let $\epsilon$ decrease to zero.

For the upper bound on the second entropy, divide each side into runs of fixed length $b$, counting corners just once. Remainders cost $O(b)$ bits. For each run keep only the conditioning on bonds within fixed distance $R$ of the run. They belong to $I^c$ for large $L$. Subadditivity gives an upper bound by the sum of these local conditional entropies and the remainder. Divide by $L$, then send $L$ to infinity, $R$ to infinity by martingale convergence for a finite alphabet, and finally $b$ to infinity. Subtracting the first entropy from the second proves \eqref{coupling}.
\end{proof}

\section{A lower tail with a common thermal rim}

Now let the couplings be independent standard Gaussians. Given $J$, sample a Gibbs state $\Gamma$ from a translation-covariant kernel, then $S$ from $\Gamma$. Assume that under each deterministic finite change $J\mapsto J+v$ the kernel is pushed forward by reweighting each state by $\exp(\beta v\cdot X)$ and normalizing, where $X_{xy}=S_xS_y$. Assume the law of $(J,S)$ is ergodic under translations, as in \cite{stationary,level}. We impose no ergodicity assumption on the pair of replicas.

Put $n=|I|=2L(L-1)$ and restrict bond vectors to $I$. Set
\[
 m=\Gamma X,\quad a=\E[X\mid\mathcal T],\quad
 q=n^{-1}\E|m|^2,\quad q_*=n^{-1}\E|a|^2,\quad \Delta=2(q_*-q),
\]
where $\mathcal T$ is the intersection of the completed fields generated by $J$ and the spins outside growing boxes. Both orientations occur equally often, so these scalars are independent of $L\ge2$. The same tail prediction is obtained with $\Gamma$ given, since every finite exterior prediction is the same pinned Gibbs mean. Thus $\E[a\mid J,\Gamma]=m$ and $\Delta\ge0$.

Given $J,U$ write $\pi$ for the Gibbs law in $Q_{3L}$ pinned to $U$, and $c=\pi X$. Draw a second sample from $\pi$ independently of the first given $J,U$, with bond products $X'$. In particular the replicas share the observed rim. We use $\pi'$ for expectation over the second sample only.

\begin{theorem}\label{tilt}
For each fixed $t>0$ and $\delta>0$, with probability tending to one,
\[
 \frac{1}{\sqrt n}\log\pi'\exp\{\beta t X\cdot(c-X')/\sqrt n\}
 \ge \beta t\Delta/2-\delta .
\]
Consequently, for every fixed $\epsilon,\eta>0$,
\begin{equation}\label{lower}
 \pr\left\{\pi'\big(X\cdot X'/n\le q+\epsilon\big)\ge e^{-\eta L}\right\}\longrightarrow1.
\end{equation}
\end{theorem}

\begin{proof}
Let $P$ be the law of the couplings and spins in the experiment, retaining all couplings and only the spins of $Q_{3L}$. Define $Q$ by keeping the law of $(J_{I^c},U)$, drawing $j=J_I$ independently standard Gaussian, and filling the interior according to $\pi$ at these couplings. By the chain rule and independence of the couplings,
\[
 \KL(P\Vert Q)=\mi(J_I;U\mid J_{I^c})=o(L).
\]
In particular an event of $Q$-probability at most $e^{-bL}$ for fixed $b>0$ has vanishing $P$-probability, by the binary relative entropy bound.

At fixed outer bonds, $U$ and spin assignment, translate $j$ to $j-\lambda X$, $\lambda=t/\sqrt n$. Under $Q$ the ratio of displaced to original joint densities has mean one, by integration in $j$ separately for each assignment. Its logarithm is
\[
 \lambda(j\cdot X-\beta n)-\lambda^2 n/2-\log\pi'\exp(-\beta\lambda X\cdot X').
\]
Indeed the numerator of the spin mass changes by a factor $e^{-\beta\lambda n}$ and the partition function changes by the displayed moment. By Markov's inequality and the entropy bound this logarithm exceeds $\delta\sqrt n$ with vanishing $P$-probability for any fixed $\delta>0$.

Under $P$, $j\cdot X/n\to\beta(1-q)$ in probability by ergodicity and Gaussian integration by parts. For the latter, differentiating the mean on one bond under a change of that coupling gives $\beta(1-m_e^2)$ within the reweighted state. Averaging the bounded derivative using the kernel covariance gives $\E[J_e X_e]=\beta\E(1-m_e^2)$. Also $X\cdot c/n\to q_*$ in probability. Indeed the prediction giving $c$ is unchanged if all spins outside the strict interior are revealed. This conditioning lies between the tail and conditioning off a ball of radius tending to infinity about each inner edge, always with $J$ given. Reverse martingale convergence and stationarity therefore give $\E|c-a|^2/n\to0$. Apply ergodicity to $X\cdot a/n$. Rearranging the density estimate proves the first assertion.

The uncentered moment $\pi'\exp(-\beta t X\cdot X'/\sqrt n)$ thus has logarithm divided by $\sqrt n$ at least $-\beta tq-\delta$ with probability tending to one, for every $\delta>0$. On failure of the event in \eqref{lower} the moment is at most
\[
 \exp(-\beta t\sqrt n(q+\epsilon))+\exp(\beta t\sqrt n-\eta L).
\]
Take $0<t<\eta/(2\sqrt2\beta)$. Both limiting normalized exponents are strictly below $-\beta tq$, proving \eqref{lower}.
\end{proof}

If $\Delta>0$, the conditional lower tail in \eqref{lower} reaches strictly below $q_*$ for small $\epsilon$. To rule out this gap it would suffice, for arbitrarily small fixed $\delta>0$, to bound the conditional probability below $q_*-\delta$ by $e^{-bL}$ for some $b>0$ on a fixed positive fraction of first samples and environments along a subsequence. Indeed take $\delta<\Delta/2$ and then $\epsilon<\Delta/2-\delta$, $\eta<b$. This upper bound remains open. A variance limit alone, such as the bond-overlap statement for almost every inverse temperature in the different experiment of \cite[Eq.~(5.5)]{IS}, does not supply this rate.

\end{document}